%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Age-based investing for regular savers},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G10, 60E15, 91B16; JEL: G11, D81},
  pdfkeywords={portfolio choice, stochastic dominance, glide paths}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Age-based investing for regular savers]{Age-based investing for regular savers}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 23, 2026}
\subjclass{MSC 2020: 91G10, 60E15, 91B16; JEL: G11, D81}

\keywords{portfolio choice, stochastic dominance, glide paths}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/age-based-investing-for-regular-savers}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A saver makes $n\ge3$ fixed positive deposits and fixes shares in $[0,1]$ by date, without borrowing, short sales or costs. Cash earns gross return $1$. On a probability space stock returns are independent copies of a positive nonconstant variable with finite mean above $1$ and positive probability of loss. We prove that exactly two types of schedules are undominated among feasible history-dependent policies. They are all cash and full stock until the last date with final share at least $b/(b+c_n)$, where $c_n$ is the last deposit and $b$ the essential supremum of the penultimate all-stock balance. The cutoff is $1$ for infinite $b$. For each other schedule an adjustment at consecutive dates weakly improves expected utility for every nondecreasing concave utility and strictly improves it for every strictly increasing strictly concave utility with both expectations finite. Companion page and archive: \url{https://mathdiscoveries.org/results/age-based-investing-for-regular-savers}.
\end{abstract}

\maketitle

\section{Which schedules survive?}
A constant stock fraction need not mean constant exposure. With unit deposits, begin with a half share. Raise the first stock holding to $3/4$ and hold half the original second balance less $1/4$ at the next trade. Then resume the original fraction on the new balance. The change removes a bet on the order of the first returns while respecting a constraint that matters when the fraction is high. Tomorrow's deposit cannot finance today's trade.

Two questions determine which schedules survive. First, when can we trade against the order of a pair of returns without borrowing? Second, if no pair admits that trade, can a policy that remembers the entire history still improve the schedule? The same balance ratio answers both questions.

\paragraph{The account.}
Start at $W_0=0$. At dates $i=1,\ldots,n$, deposit a deterministic $c_i>0$ before trading. In units of cash the balance and end-of-date wealth are
\[
 B_i=W_{i-1}+c_i,\qquad W_i=B_i+X_i(R_i-1).
\]
Cash has gross return $1$. Unless stated otherwise the measurable stock returns are independent copies of a nonconstant $R$ with
\[
 R>0\ \text{a.s.},\quad 1<\mathbb E R<\infty,\quad
 \mathbb P(R<1)>0.
\]
There are no costs. A feasible stock holding $X_i$ is a measurable function of earlier returns alone and satisfies $0\le X_i\le B_i$ almost surely. 
\begin{lemma}[Own-balance rule]\label{lem:rule}
An age-based schedule fixes $z_i\in[0,1]$ and uses $X_i=z_iB_i$. Substitution determines a unique policy on the horizon, path by path. The identity holds at every step of the recursion even if continued beyond the horizon. Feasibility needs only positive deposits, almost surely positive returns and shares in the indicated range, by induction and measurability of the recursive functions.
\end{lemma}
Write $W=W_n$. Every feasible policy has positive integrable final wealth since $W_i\le B_i\max(1,R_i)$ almost surely. Say a policy \emph{dominates} the schedule if its final wealth $W'$ satisfies
\[
 \mathbb E U(W')\ge\mathbb E U(W)
\]
for every nondecreasing concave real utility on $(0,\infty)$, and strictly so for every strictly increasing strictly concave utility for which both expectations are finite. An affine upper bound gives meaning to the weak comparison even at $-\infty$. One feasible policy must work for all these utilities. It may depend on the schedule and remember its balance history. In Theorem~\ref{thm:shift} the saver remembers the shift $e$ and tracks the original schedule's balance $B_{i+1}$. The new balance alone need not determine the next holding.

\paragraph{Where the threshold comes from.}
For $n\ge2$ put $u=\operatorname{ess\,sup}R$ and
\[
 b=\sum_{j=1}^{n-1}c_j u^{n-1-j},\qquad
 t=\begin{cases}b/(b+c_n)&b<\infty,\\1&b=\infty.\end{cases}
\]
Here $u^0=1$ even at infinity. 
\begin{lemma}[Penultimate balance]\label{lem:bound}
Under full stock exposure $b$ is the essential supremum of $B_{n-1}$, before the penultimate return. Indeed the balance is the sum above with powers replaced by products of the intervening returns. Independence lets every factor approach $u$ simultaneously with positive probability, or exceed any fixed bound if $u$ is infinite. For $n=2$ the empty product gives $b=c_1$. Every feasible policy also has $B_{n-1}\le b$ almost surely by the wealth bound and $u>1$. Unit deposits give $b=\sum_{j=0}^{n-2}u^j$.
\end{lemma}
\begin{highlightbox}
\begin{theorem}[Classification]\label{thm:main}
For $n\ge3$ a schedule is undominated among all feasible policies exactly in the following cases:
\[
 \begin{aligned}
 &z_i=0\quad\text{for all }i,\quad\text{or}\\
 &z_i=1\quad(i<n),\qquad z_n\ge t .
 \end{aligned}
\]
In particular the linear glide path $z_i=(n-i+1)/n$ and each constant share $s\in(0,1)$ are dominated.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Two deposits]\label{thm:short}
For $n=2$ the complete list is
\[
 z_2(c_1+c_2)=z_1c_1
 \quad\text{or}\quad z_1=1,\quad z_2\ge t .
\]
\end{theorem}

\begin{corollary}[Two exceptions]\label{cor:short}
For equal unit deposits the glide path $(1,1/2)$ survives, as does $(1/2,1/4)$, which lies outside the longer-horizon list.
\end{corollary}
The geometry is simplest in coordinates $(z_1,z_n)$. With two equal deposits, the surviving schedules trace the line from $(0,0)$ to $(1,1/2)$ and then the vertical segment to $(1,1)$. For $n\ge3$ only the origin and the closed segment from $(1,t)$ to $(1,1)$ remain. The origin requires cash throughout and the segment requires full stock at every earlier date. Unbounded returns shrink the segment to a point.

\section{Trading against a swapped pair}
\begin{theorem}[A feasible replacement]\label{thm:shift}
Choose consecutive dates $i,i+1$ in the horizon. Put $B=B_i$, $c=c_{i+1}$, $y=z_i$, $z=z_{i+1}$ and
\[
 \begin{aligned}
 k&=yB-z(B+c),\\
 e&=\begin{cases} k/2 & k\ge0,\\
 -\min(-k/2,(1-y)B)&k<0.\end{cases}
 \end{aligned}
\]
Hold $yB-e$ then $zB_{i+1}+e$ in stock, using both balances of the original schedule. Follow the schedule up to the pair and use its fractions on the new balance afterwards. This policy is feasible and dominates if $\mathbb P(e\ne0)>0$.
\end{theorem}
\begin{lemma}[Activity]\label{lem:active}
For $n\ge3$ every schedule outside the classification admits a fixed pair with $\mathbb P(e\ne0)>0$.
\end{lemma}
\begin{proof}
Given returns $r,s$ on the pair, write $D=B(1-y)+yBr+c$. The second balance becomes $D-e(r-1)$. Everything required is observable at the respective trade. If $k\ge0$, then $0\le e\le yB(1-z)$, so the first position is feasible and $er\le(1-z)D$ proves the second upper bound. If $k<0$, put $f=-e\ge0$. If $y=1$ then $f=0$ and both holdings are unchanged. In all cases with $k<0$, $f\le(1-y)B$ and $f\le-k\le z[B(1-y)+c]\le zD$. The second cash position is $(1-z)D+fr\ge0$. This proves feasibility in both cases.

Write $G_j=1+z_j(R_j-1)$ and $A=\prod_{j>i+1}G_j$. Swapping $r,s$ in the original wealth gives $W^\tau$. Expansion of $D(1+z(s-1))$ cancels its constant and product terms under the swap. Later deposits cancel from differences. Thus
\[
 W-W^\tau=Ak(r-s),\qquad W-W'=Ae(r-s).
\]
So $W'=(1-q)W+qW^\tau$, where $q=e/k$ for nonzero $k$ and zero otherwise. The weight lies in $[0,1/2]$ and depends only on the prefix. The swap preserves the law and leaves $q$ unchanged. Integrating gives equal means, and integrating the concavity inequality gives the weak utility comparison. Indeed if the original expectation is finite the weighted lower bound is integrable, and otherwise the comparison is automatic. Strict concavity gives strict gain on $\{e\ne0,r\ne s\}$. Independence of the prefix and the pair and nonconstancy give positive probability there whenever the shift is active.

Suppose every pair is inactive. Then almost surely $k\le0$ on each pair and $k=0$ whenever $y<1$. For two dates this gives exactly the stated alternatives. Otherwise a zero first share propagates forward, and a positive first share forces every share positive by $k\le0$. In the latter case each $B_i$ after the first is nonconstant. Conditional on the returns before date $i-1$, it is a positive-slope affine function of the independent return at that date. For $2\le i<n$, the identity $(y-z)B_i=zc$ would force $y=z$ and $zc=0$, impossible. Hence all these shares are full. Now $z_2=1$ rules out $z_1<1$ by the first pair's identity. The final inequality requires $z_n\ge B_{n-1}/(B_{n-1}+c_n)$ almost surely. Its essential supremum gives exactly $t$. This proves existence of an active pair off the lists.
\end{proof}

\section{Why the boundary is inclusive}
For cash, take $S=\sum_i c_i$ and $U(x)=\min(x,S)$. A weak improvement must finish at least at $S$ almost surely. At the first date with positive stock exposure of positive probability, intersect that event with losses from then on. Independence gives positive probability of finishing below $S$, a contradiction. For full stock, independence gives
\[
 \mathbb E W_i=\mathbb E B_i+(\mathbb E R-1)\mathbb E X_i
 \le(\mathbb E R)\mathbb E B_i .
\]
Equality of terminal means requires equality at every step, hence full exposure almost surely. Linear utility demands at least that mean. In both cases identical wealth precludes strict improvement for the bounded utility $-1/(1+x)$.

For the remaining schedules let $a=z_n\in(0,1)$. Choose $\gamma>0$ so that
\[
 h(a)=0,\quad h(w)=\mathbb E[(R-1)(1+w(R-1))^{-\gamma}]
\]
for $0\le w<1$. At $\gamma=0$ the value at $a$ is positive. Continuity on bounded exponent intervals follows by domination by a constant times $|R-1|$. The gains contribute at most $\mathbb E(R-1)^+$ while losses bounded away from zero have positive probability and drive the integral negative. Indeed some $\epsilon>0$ satisfies $\mathbb P(R\le1-\epsilon)>0$, and the integrand there is at most $-\epsilon(1-a\epsilon)^{-\gamma}$. This proves the root assertion by the intermediate value theorem. Also $h$ decreases in $w$ by pointwise comparison for either sign of $R-1$.

Take $U'(x)=x^{-\gamma}$. Since $W\ge(1-a)c_n$, $U(W)$ is integrable. For a competitor write $Y_i=X'_i-z_i B'_i$. Subtracting the two recursions and iterating gives
\[
 W'-W=\sum_i Y_i(R_i-1)\prod_{j>i}G_j .
\]
Even after multiplication by $U'(W)$ every summand is integrable by bounded marginal utility at $W$, $|Y_i|\le B'_i$ and independence. At the final date its expectation is zero by $h(a)=0$.

For earlier dates freeze all returns except $R_i$. Write $B_n=Q+v(R_i-1)$ where $Q$ sets $R_i=1$. With full stock before the last date,
\[
 v=B_i\prod_{i<j<n}R_j\le b,\qquad Q\ge v+c_n.
\]
The bound follows by expanding the deposits through date $i$ and bounding each return by $u$ (for two dates $v=c_1$). Thus $w=v/Q\le t\le a$. Integrating the weighted summand in $R_i$ gives
\[
 Y_i\Big(\prod_{j>i}G_j\Big)(QG_n)^{-\gamma}h(w)\le0,
\]
because $Y_i\le0$ and $h(w)\ge0$. On the extra two-date line $Q=c_1+c_2$ and $v=z_1c_1=aQ$, so the same expression vanishes regardless of $Y_1$.

In particular at $i=n-1$ on the full-stock prefix we have $w=B_{n-1}/(B_{n-1}+c_n)$. Its largest essential value simultaneously prevents the last shift and makes the marginal sign favorable. No atom at the upper endpoint is required.

Integrating gives $\mathbb E[U'(W)(W'-W)]\le0$. The tangent at $W$ majorizes $U(W')$ strictly wherever the two wealths differ. Hence $\mathbb E U(W')\le\mathbb E U(W)$ with equality only for identical final wealth almost surely. A weak improvement must give equality. This proves both classifications. For the linear schedule the second share is interior when $n\ge3$, and a constant interior schedule already fails at the first date.

\section{Equal deposits and dependent returns}
\begin{corollary}[Glide path]\label{cor:glide}
For unit deposits and $n\ge3$, keep the original glide path until the last pair. Almost surely $e=W_{n-2}/(2n)$ and the last holdings are $2B_{n-1}/n-e$ and $B_n/n+e$. The policy is feasible, dominates and preserves the mean. If $\sigma^2=\operatorname{Var}R<\infty$, both terminal wealths are square integrable and the variance reduction is
\[
 \Delta_g=\sigma^2\mathbb E[W_{n-2}^2]/(2n^2).
\]
\end{corollary}
\begin{corollary}[Constant mix]\label{cor:mix}
For unit deposits, $n\ge3$ and constant $0<s<1$, put $f=\min(s/2,1-s)$. The first shift is $e=-f$. Hold $s+f$ and $sB_2-f$, then the share $s$ of the new balance. This feasible policy dominates and preserves the mean. For finite variance both terminal wealths are square integrable. If also $s\le2/3$, the variance reduction is
\[
 \Delta_s=(s^2\sigma^2/2)
  \big(\mathbb E[(1+s(R-1))^2]\big)^{n-2}.
\]
\end{corollary}
The respective gaps are $W_{n-2}/n$ and $-s$. Square integrability follows from the product bound. In the ranges of the formulas $2e=k$, so the new wealth is the midpoint of the swapped outcomes. Hence old variance less new variance is
\[
 \mathbb E[(W-W^\tau)^2]/4
 =\sigma^2\mathbb E[A^2]\mathbb E[k^2]/2
\]
by independence, giving both expressions.
\begin{corollary}[Two-point check]\label{cor:num}
For three unit deposits and independent returns taking $1/2$ and $2$ with equal probabilities the last-pair shift reduces glide-path variance by $\val{saving}$.
\end{corollary}
Indeed $W_1=R_1$. The saving is the product of the return variance and the second moment divided by $2n^2$, hence
\[
 \frac{(2-1/2)^2}{4}\,
 \frac{2^2+(1/2)^2}{2}\,
 \frac{1}{2\cdot 3^2}=\val{saving}.
\]
Exact enumeration also checks both budget constraints on every path and verifies agreement of the means and the variance formula.

\begin{proposition}[Exchangeable returns]\label{prop:exchange}
For unit deposits and $n\ge3$, replace the return assumptions by measurable, almost surely positive exchangeable returns, $\mathbb E[R_1^n]<\infty$ and $\mathbb P(R_1\ne R_2)>0$. The glide and interior constant-share replacements remain feasible and dominate their respective schedules.
\end{proposition}
\begin{proof}
By H\"older's inequality $n\prod_i\max(1,R_i)$ is an integrable upper bound. Both shifts are nonzero almost surely. Permutation invariance provides the swap identity in law and positive mismatch on the selected pair. The utility argument therefore still applies.
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver} ($226$ public declarations axiom-checked in the sealed snapshot; $250$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 11/11 exact (automated check only). Witnesses (AgeBasedAllocationDominatedRegularSaver/axioms.out): 11 of 11 binder-inhabitation checks and 1 standalone sanity check checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $18$ definitions ($5$ core + $13$ supporting), $11$ theorem signatures), $11$ of $11$ binder-inhabitation checks and $1$ standalone sanity check checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/age-based-investing-for-regular-savers}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2027-\allowbreak{}01-\allowbreak{}01-\allowbreak{}000164}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Lemma~\ref{lem:rule}: Own-balance rule & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}age\allowbreak{}Rule\_\allowbreak{}characterization} \\
Lemma~\ref{lem:bound}: Penultimate balance & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}max\allowbreak{}Balance\_\allowbreak{}characterization} \\
Theorem~\ref{thm:main}: Classification & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}age\_\allowbreak{}rule\_\allowbreak{}classification} \\
Theorem~\ref{thm:short}: Two deposits & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}two\_\allowbreak{}date\_\allowbreak{}classification} \\
Corollary~\ref{cor:short}: Two exceptions & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}three\_\allowbreak{}dates\_\allowbreak{}needed} \\
Theorem~\ref{thm:shift}: A feasible replacement & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}two\_\allowbreak{}date\_\allowbreak{}shift\_\allowbreak{}dominates} \\
Lemma~\ref{lem:active}: Activity & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}exists\_\allowbreak{}active\_\allowbreak{}shift} \\
Corollary~\ref{cor:glide}: Glide path & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}glide\_\allowbreak{}path\_\allowbreak{}replacement} \\
Corollary~\ref{cor:mix}: Constant mix & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}constant\_\allowbreak{}share\_\allowbreak{}replacement} \\
Corollary~\ref{cor:num}: Two-point check & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}glide\_\allowbreak{}path\_\allowbreak{}variance\_\allowbreak{}example} \\
Proposition~\ref{prop:exchange}: Exchangeable returns & Lean Kernel & \texttt{Age\allowbreak{}Based\allowbreak{}Allocation\allowbreak{}Dominated\allowbreak{}Regular\allowbreak{}Saver.\allowbreak{}exchangeable\_\allowbreak{}returns\_\allowbreak{}replacements} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior work and scope}
Cox and Leland~\cite[Proposition~2, equations (23)--(24)]{cl} interchange adjacent up and down moves to test path independence. Their terminal utility problem allows borrowing and short sales at nonnegative wealth, with no later deposits. Here full stock gives $c_1rs+c_2s$ over two dates. Reversing the returns gives a gap of $-c_2(r-s)$, yet the schedule survives by Theorem~\ref{thm:short}. Without the cap, $e=k/2$ in Theorem~\ref{thm:shift} would need $c_1+c_2/2>c_1$ initially.

Vanduffel and coauthors~\cite[Theorem~1]{dca} invest $W_0\pi_i$ at $t_i$ in their July 2011 manuscript. At interest rate $r$, positive instalments give our all-stock payoff in cash units with deposits $e^{-rt_i}W_0\pi_i$ on their grid. They condition on the terminal stock price and buy options at inception. In their Brownian model the price in equation (18) includes the present value of every later instalment. Our saver lacks that sum.

Levy and Levy~\cite[equations (5)--(8), Theorem~2]{ll} target a constant stock fraction $a$ of total wealth. Their financial wealth $F$ and future savings value $HC$ correspond to $B_i$ and $H_i=\sum_{j>i}c_j$ in cash units. Their continuous-time calculation gives an average glide path for constant saving. The exact target~\cite[equation (7)]{ll} is $a(B_i+H_i)$ in stock.

Levy and Levy~\cite[Table~3, p.~34]{expglide} suggest capping the stock fraction of financial wealth at one. For two deposits, $H_1=c_2$ and $H_2=0$. Their capped endpoints $z_1=\min\{a(c_1+c_2)/c_1,1\}$ and $z_2=a$ trace both branches of Theorem~\ref{thm:short} as $a$ ranges from zero to one, meeting at $a=t$. For a return with two values, the proof of Proposition~3 in~\cite{cl} with its Example~4 also gives survival for $0<a\le t$. Precisely these pairs survive against all feasible policies. With more dates the target can depend on the realized balance, while Theorem~\ref{thm:main} treats fixed schedules.

Levy and Levy~\cite[Table~1, Proposition~2, Theorem~1]{ll} compare means for products of returns and prove dominance under continuous trading in a geometric Brownian model. Their discrete example shows that averaging fractions need not give second-order dominance. For their stock-then-cash pattern $(1,0)$ with our deposits, Theorem~\ref{thm:shift} invests $c_1/2$ dollars at each trade, giving $c_2+c_1(r+s)/2$.

Levy~\cite[Propositions~1 and~2]{buyhold} rules out second-order dominance of buy-and-hold by a constant stock fraction or a finite lottery over such strategies. With one stake both payoffs are symmetric in $r,s$. At constant fraction $y$, a second deposit adds $c_2[1+y(s-1)]$. Swapping returns now gives a gap $yc_2(s-r)$, so $k=-yc_2$ in Theorem~\ref{thm:shift}.

Levy~\cite[Theorem~1 and Appendix~A]{timing} compares all-or-nothing switching with constant fractions for one stake by first-order dominance as the horizon grows. Our trade preserves the mean. Bernard and Kwak~\cite[equations (2) and (12)]{bk} recover preferences for a wealth-dependent rule in a self-financing diffusion without our holding cap (March 2013 manuscript). \v{C}ern\'y and Melicher\v{c}\'ik~\cite[Theorem~2.5]{life} allow balance dependence for a specified preference (\href{https://arxiv.org/abs/1801.00980v3}{arXiv:1801.00980v3}).

For a continuously rebalanced lump sum, time-averaging a deterministic stock fraction preserves the mean without raising variance~\cite[Proposition~3.1]{fv} (December 2018 author text). For repeated deposits~\cite[Tables~4.1--4.3]{flv} is numerical.

Dybvig~\cite[Theorem~1]{dyb} prices distributions in complete markets. The abstract of Bernard, Boyle and Vanduffel~\cite{eff} also addresses cost efficiency. Our swapped payoff may be unattainable. Its weight depends on past returns, unlike the fixed weights in the majorization result excerpted from~\cite{orders}.

Huang, Vertinsky and Ziemba~\cite{hvz} compare returns date by date. We read their theorems only as restated by Jeffrey. By second-order dominance this ranks no two shares, as mean and expected loss both grow with the share.

We found no copy of the next two works. The abstract of Gollier~\cite{gollier} calls alternating between all stock and all cash inefficient by second-order dominance. It mentions neither deposits nor fixed shares strictly between zero and one. We claim no novelty for such all-or-nothing schedules. The abstract of Levy and Roll~\cite{levyroll} calls linear glide paths suboptimal and favors exponential ones. It leaves open whether the chapter has our classification or partial swap.

The constrained classification and the feasible partial swap were not found in the searches logged. We claim no priority for them. We leave optimality and undominatedness of the replacement open.

\section{Data availability and use of AI}
The companion repository contains the Lean proofs and an exact script for Corollary~\ref{cor:num}. AI systems generated and checked the mathematics, formalization and exposition. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{saving}{17/256}{%
  \textbf{[MISSING VAL: #1]}}%
}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{bk} C. Bernard, M. Kwak. Dynamic preferences for popular investment strategies in pension funds. Scand. Actuar. J. (2016), 398--419.
\bibitem{cl} J. Cox, H. Leland. On dynamic investment strategies. J. Econ. Dyn. Control 24 (2000), 1859--1880.
\bibitem{dca} S. Vanduffel, A. Ahcan, L. Henrard, M. Maj. An Explicit Option-Based Strategy That Outperforms Dollar Cost Averaging. Int. J. Theor. Appl. Finance 15 (2012), 1250013.
\bibitem{dyb} P. Dybvig. Inefficient Dynamic Portfolio Strategies or How to Throw Away a Million Dollars in the Stock Market. Rev. Financ. Stud. 1 (1988), 67--88.
\bibitem{eff} C. Bernard, P. P. Boyle, S. Vanduffel. Explicit Representation of Cost-Efficient Strategies. Finance 35 (2014), 5--55.
\bibitem{flv} P. Forsyth, Y. Li, K. Vetzal. Are target date funds dinosaurs? Failure to adapt can lead to extinction. \href{https://arxiv.org/abs/1705.00543}{arXiv:1705.00543} (2017).
\bibitem{fv} P. Forsyth, K. Vetzal. Optimal Asset Allocation for Retirement Saving: Deterministic vs. Time Consistent Adaptive Strategies. Appl. Math. Finance 26 (2019), 1--37.
\bibitem{life} A. \v{C}ern\'y, I. Melicher\v{c}\'ik. Simple explicit formula for near-optimal stochastic lifestyling. Eur. J. Oper. Res. 284 (2020), 769--778.
\bibitem{ll} H. Levy, M. Levy. The cost of diversification over time, and a simple way to improve target-date funds. J. Bank. Finance 122 (2021), 105995.
\bibitem{orders} M. Shaked, J. G. Shanthikumar. Stochastic Orders. Springer (2007).
\bibitem{timing} M. Levy. The cost of uninformed market timing. Eur. J. Oper. Res. 326 (2025), 724--731.
\bibitem{buyhold} M. Levy. Does constant asset allocation dominate buy-and-hold? Finance Res. Lett. 62 (2024), 105207.
\bibitem{levyroll} M. Levy, R. Roll. Target Date Funds, and How to Improve Them. In \emph{Mutual Fund Selection}, Palgrave Macmillan (2024), 97--115.
\bibitem{gollier} C. Gollier. On the Inefficiency of Bang-Bang and Stop-Loss Portfolio Strategies. J. Risk Uncertain. 14 (1997), 143--154.
\bibitem{expglide} M. Levy, H. Levy. Exponential Glide Paths. J. Invest. Manag. 20 (2022), no. 1, 25--36.
\bibitem{hvz} C. C. Huang, I. Vertinsky, W. T. Ziemba. On Multiperiod Stochastic Dominance. J. Financ. Quant. Anal. 13 (1978), 1--13. Restated in S. R. Jeffrey, Minnesota Staff Paper P87-15 (1987).
\end{thebibliography}
